\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=30mm,headheight=15pt,headsep=17pt]{geometry}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{HTML}{183854}
\definecolor{accent}{HTML}{106362}
\hypersetup{colorlinks=true,urlcolor=accent,citecolor=accent,linkcolor=accent,pdfauthor={Saman Farhat},pdftitle={Rota's basis conjecture for flags with small rank increments}}
\newtheorem{theorem}{Theorem}

\newcommand{\cl}{\operatorname{cl}}

\newcommand{\hd}[1]{\subsection*{#1}}
\newcommand{\lab}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\pf}{\par\noindent\textit{Proof.}\enspace}
\newcommand{\done}{\unskip\nobreak\hfill\(\square\)\par\smallskip}

\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage{unified-manuscript}
\AtBeginDocument{\setlength{\headwidth}{\textwidth}}
\renewcommand{\sfManuscriptRunningTitle}{Rota’s basis conjecture for flags with small rank increments}
\renewcommand{\sfDisclosureText}{AI tools assisted in preparing this manuscript. The author takes responsibility for its content.}
\AtBeginDocument{\hypersetup{pdftitle={Rota’s basis conjecture for flags with small rank increments},pdfauthor={Saman Farhat}}}
\begin{document}
\sfManuscriptTitle{Rota’s basis conjecture for flags with small rank increments}{Saman Farhat}

\begin{abstract}
We prove Rota's basis conjecture for $n$ bases of a rank-$n$ matroid $M$ that are adapted to a common flag of flats with rank increments at most three: the bases can be arranged as rows so that every column is again a basis. A flag is a chain of flats, its rank increments are the rank differences between consecutive flats, and an adapted basis meets every flat of the chain in a basis of that flat. The columns for the entries between two consecutive flats can then be prescribed in advance as blocks of consecutive columns, in any order. The key step in the proof orders any cyclic list of rank-three bases so that each row occupies three consecutive columns and each column is a basis. It uses no representation. If $n-1$ adapted bases are given and, for each pair of consecutive flats of rank difference three, the matroid formed by the entries between them after contracting the lower flat is representable over $\mathbb F_2$, then one placement of these rows is completed by every basis of every matroid obtained from $M$ by adding elements without raising its rank. Up to a change of coordinates, this binary case reduces to four tests, which a table settles.
\end{abstract}
\par

\section{Introduction}\label{intro}
Rota's basis conjecture~\cite{HR} asks whether $n$ bases of a rank-$n$ matroid, written as rows, can be permuted within their rows so every column is a basis. Each column then uses one entry from every row. Repeated elements across rows are allowed. The asymptotic packing theorem of Montgomery and Sauermann~\cite{MS} guarantees at least $(1-o(1))n$ disjoint transversal bases, where a transversal basis, also called a rainbow basis, is a basis with one entry from each row. Here we seek every column under a common structural condition on the rows: they are all adapted to one flag of flats.

We follow Oxley~\cite{O} for matroid terminology. Let $M$ be a finite matroid of rank $n$ with rank function $r$ and closure $\cl$. A flat is a set equal to its closure. Consider a flag
\[
 F_0\subsetneq F_1\subsetneq\cdots\subsetneq F_b,\qquad
 r(F_0)=0,\quad r(F_b)=n,\quad d_j=r(F_j)-r(F_{j-1}).
\]
We call $d_j$ the $j$-th \emph{increment} of the flag. The increments are positive and sum to $n$. A basis $B$ of $M$ is \emph{adapted} to the flag if $|B\cap F_j|=r(F_j)$ for every $j$, so that $B$ meets every flat of the flag in a basis of that flat. The $j$-th \emph{layer} of the flag is the matroid $(M|F_j)/F_{j-1}$, which has rank $d_j$. By the contraction rank formula $r_{(M|F_j)/F_{j-1}}(X)=r(X\cup F_{j-1})-r(F_{j-1})$ for $X\subseteq F_j$, the entries of an adapted basis in $F_j\setminus F_{j-1}$ form a basis of layer $j$. We call them the layer $j$ entries of the basis. So an adapted basis consists of one basis from each layer.

The condition suggests a plan. If every column of an arrangement contains a basis of each layer, then the union of these bases is a basis of $M$: added in the order of the layers, each raises the rank by the increment of its layer. So we may reserve a block of consecutive columns for each layer and arrange the rows inside each layer separately. The blocks are the same for every row, up to a cyclic shift. Rows and columns of an $n\times n$ array are indexed by the residues modulo $n$. A cyclic interval is a set of residues of the form $\{a,a+1,\ldots,a+\ell-1\}$, and $i+I$ denotes $\{i+a:a\in I\}$.

\begin{theorem}\label{all}
Suppose $n$ bases of $M$ are written as rows $0,\ldots,n-1$. If every row is adapted and $d_j\le3$ for all $j$, all columns can be made bases. More precisely, partition the residues modulo $n$ into consecutive cyclic intervals $I_j$ of lengths $d_j$ in any order. Row $i$ can place its layer $j$ entries in the columns $i+I_j$, and every column is then a basis.
\end{theorem}

For instance, with increments $1,1,3$ in that order, $n=5$ and row $i$ puts its entries of the three layers in column $i$, in column $i+1$, and in columns $i+2,i+3,i+4$.

The second theorem concerns a prefix of $n-1$ rows, placed before the last basis is known. A \emph{rank-preserving extension} of $M$ is a matroid $N$ whose ground set contains $E(M)$, such that $N|E(M)=M$ and $r(N)=n$. The last basis is a basis of such an extension.

\begin{theorem}\label{prefix}
Let $n\ge2$. Suppose $n-1$ adapted rows are given, $d_j\le3$ for all $j$, and each layer of rank three, restricted to the entries of these rows, is representable over $\mathbb F_2$. There is one arrangement of these rows that accepts every last basis in every rank-preserving extension of $M$. That is, in each such extension the last basis alone can be permuted to complete all columns.
\end{theorem}

The first theorem needs no representation. The second puts no flag condition on the last row, and the matroid may grow by new elements as long as its rank stays $n$. It requires a representation only of the rank-three layers, and only on the entries that occur.

For increments one and two, Ercan~\cite{E} proves the second theorem in a stronger form: the $n-1$ rows arrive in succession, each is placed when it arrives, and the cells allotted to each layer are prescribed in advance (Theorem~28 there). The same section gives the conclusion of the second theorem for a flag whose $h$ increments are all equal to a prime $d$, when each layer is a projective geometry over a field of characteristic $d$. A second paper~\cite{E2} treats a flag whose $a$ increments are all equal to $d$. If each layer is representable over a field of characteristic zero and $a\ge\lceil d/2\rceil$, the $ad$ adapted bases are placed as they arrive, with the cells of each layer prescribed in advance; for bases of a vector space the first $ad-1$ of them admit such a placement with the last basis arbitrary (Theorem~15.1 and Corollary~15.2 there). A remark following the corollary extends this to flags obtained by refining each increment into smaller ones. The two theorems above hold for arbitrary matroids; a representation enters only in the second, for its binary rank-three layers.

Online research notes on flag blocks~\cite{D} take another route. A Hall criterion there tiles the array by square blocks and lifts local square arrangements to a full arrangement for bases adapted to a common flag, under tiling conditions and with the square statement in each layer as a hypothesis. A follow-up note there replaces divisibility by the rank of a layer with blocks of mixed sizes, each needing its own local rectangular arrangement. We use overlapping cyclic intervals instead: every row occupies three consecutive columns, shifted by one from row to row, so a layer of increment three is handled even when three does not divide $n$. Our proof of the second theorem uses the whole prefix and treats binary layers of increment three. A finite example in Section~\ref{example} separates the hypotheses of the two theorems.

Both proofs come down to statements about single layers of rank at most three. For a layer of rank three, Section~\ref{cyclic} proves that the cyclic arrangement just described exists for every rank-three matroid and in any prescribed cyclic order of the rows, and Section~\ref{lift} lifts the arrangements through the flag. For bases of vector spaces over fields of characteristic zero or 3, an online form of the cyclic statement is Theorem~6 of~\cite{E}. For the second theorem, a criterion of Hall's type in Section~\ref{arrange} reduces the claim to conditions inside single layers. They are immediate for increment one and follow from a path argument for increment two. For increment three they are checked by a table of 140 entries in Section~\ref{certificate}. The binary hypothesis matters here in two ways. In the proof, the spans of the three short columns of a rank-three layer cut the layer's flat by three hyperplanes, one after the other, and the rank must drop at each cut. That takes an entry of an earlier row lying on two of the hyperplanes and off the third. In a binary plane two independent entries already realize two of the three directions, so such an entry exists. The continuation rule behind the table also fails over $\mathbb F_3$, as an example at the end of Section~\ref{certificate} shows. The first theorem needs none of this. It rests on the rank-three statement of the next section.

\section{Three consecutive positions}\label{cyclic}
Throughout this section, work in a fixed matroid of rank three. A row is a list of three entries forming a basis. A point means a parallel class of nonloops. A line is a flat of rank two. Write $B(a,b,c)$ when the three entries $a,b,c$ form a basis. Fix a nonloop $x$. An entry parallel to $x$ is a copy of $x$. Every entry $a$ that is not parallel to $x$ has a \emph{direction} with respect to $x$: its parallel class in the rank-two contraction by $x$, which is equivalently the line through $x$ and $a$. Two such entries $a,b$ have different directions precisely when $B(x,a,b)$ holds, because $a$ and $b$ are parallel in the contraction by $x$ exactly when some line contains $x$, $a$ and $b$.

\lab{Cyclic lemma}Take any $m\ge3$ rows, each a basis of the same rank-three matroid. Indices are taken modulo $m$. There is an order $(p_i,q_i,s_i)$ of each row such that
\[
       \text{column }i=\{p_i,q_{i-1},s_{i-2}\}\quad\text{is a basis for every }i.
\]
Thus row $i$ uses columns $i,i+1,i+2$. The rows may be listed in any prescribed cyclic order. For $m=4$ the placement has the following shape, and each column is a basis.
\[
\begin{array}{c|cccc}
 &0&1&2&3\\\hline
\text{row }0&p_0&q_0&s_0&\\
\text{row }1&&p_1&q_1&s_1\\
\text{row }2&s_2&&p_2&q_2\\
\text{row }3&q_3&s_3&&p_3
\end{array}
\]
For bases of vector spaces, part of the lemma is known in a stronger form. If $m>3$ and $3\nmid m$, Theorem~6 of~\cite{E} places the bases of a three-dimensional vector space over a field of characteristic zero or 3 online on an incidence structure in which each column is served by three consecutive rows, as in the lemma: each row is fixed when it arrives, whatever the order of arrival. The lemma above needs the whole list in advance. In return it needs no representation, as Theorem~\ref{all} requires of its layers, and it allows every $m\ge3$.

\hd{Two elementary choices}
\lab{Insertion}Suppose a line $H$ avoids $x$. From a fresh basis, one not yet placed, choose $e$ off $H$ so the remaining two entries have distinct directions modulo $x$.

If the basis contains a copy of $x$, take it for $e$. It lies off $H$, and the other two entries form a basis with $x$, since exchanging an entry for a parallel one changes no rank. Otherwise all three entries have directions. If all three directions differ, any entry off $H$ works, and one exists because a line cannot contain a basis. Otherwise two entries have the same direction. These two are independent before contraction, so their line contains $x$. That line is not $H$, so at least one of the two lies off $H$; take that one. The remaining two entries have distinct directions, since all three cannot have the same direction: they form a basis.

\lab{Orientation}Given two different boundary directions $A,D$ and two different offered directions $u,v$, one can order the latter so the first avoids $A$ and the second avoids $D$. Each slot has at least one candidate because $u\ne v$. The candidates of the two slots cannot both be the same single direction: it would then equal both $A$ and $D$, but $A\ne D$. So the options together contain both directions, and such an order exists.

\pf
We prove the cyclic lemma. Call two rows neighbors if they are consecutive in the cyclic order. A triple of two neighbors is \emph{mixed} if it has two entries in one of the rows and one in the other. The proof has two cases. If some mixed triple of neighbors is dependent, those two rows supply a starting entry $x$, and each further row is placed with the Insertion rule. Otherwise each slot of the last row has at most one forbidden entry, and we adjust the preceding row to keep those restrictions compatible.

\hd{Starting from a dependent triple}
Suppose two neighbors contain a dependent mixed triple. Rotate the indices to call them rows 0 and 1. If two entries of the triple lie in row 1 rather than row 0, reverse the cyclic order first. Reversal preserves the problem. The reflection sends row $i$ to $-i$ and a column $c$ to $2-c$. Say that an entry of row $i$ lying in column $i+a$ has offset $a$. The reflection turns offset $a$ into $2-a$. So in the original indexing, reverse the three slots in every row and shift the reflected column indices by two. We may thus assume that the dependent triple has two entries in row 0.

\hd{Choose the first two rows}
Write the first row as $(x,q_0,s_0)$ and reserve $p_1$ from the next row so that
\[
   \cl(q_0,p_1)=\cl(q_0,x),\qquad B(x,v,w),
\]
where $v,w$ are the remaining entries of row 1. Here and below closure of a list means closure of its set.

If the rows share a point, take its copies for $x,p_1$; then $q_0,s_0$ are the other entries of row 0 and $v,w$ those of row 1. Otherwise use the given dependent triple. Write it as $\{a,b,p_1\}$ with $a,b$ in row 0, so that $v,w$ are the other entries of row 1. Either entry of the pair in row 0 can serve as $x$, provided it avoids $\cl(v,w)$; the other serves as $q_0$. Both cannot lie on that line, as it would then be $\cl(a,b)$ and contain $p_1$ too. For either choice, $B(x,v,w)$ holds because the rows share no point, and $p_1$ lies on $\cl(q_0,x)$ without being parallel to $q_0$, which gives the line equality.

Order $v,w$ as $q_1,s_1$ by Orientation, with boundary directions those of $s_0$ and $q_0$. We obtain $B(x,s_0,q_1)$ and $B(x,s_1,q_0)$ since $s_0,q_0$ differ in direction, row 0 being a basis. 
\hd{Insert the remaining rows}
Just before row $t$, starting with $t=2$, maintain
\[
            B(x,s_{t-2},q_{t-1}),\qquad B(x,s_{t-1},q_0).
\]
Both conditions hold at $t=2$. By the first one, $s_{t-2},q_{t-1}$ span a line avoiding $x$. By insertion choose $p_t$ in row $t$ outside it, completing column $t$. Orient the other two entries as $q_t,s_t$ against $s_{t-1},q_0$. This gives exactly the two conditions for the next step. Earlier completed columns stay fixed.

After row $m-1$ the first condition gives column $0$. The second gives $B(x,s_{m-1},q_0)$. The line equality places $x$ in $\cl(q_0,p_1)$, so $B(p_1,s_{m-1},q_0)$ and column $1$ is a basis. This finishes the dependent case, including $m=3$.

\hd{Closing the cycle in general position}
Suppose every mixed triple of neighbors is independent; call this general position. In particular no neighbors share a point: a shared point, together with a further entry of either row, would be a dependent triple. Hence a line through an entry of a neighbor of a row contains at most one entry of that row.

\hd{Leave one row to fill}
Order rows $0,1$ arbitrarily. For $t=2,\ldots,m-2$ pick $p_t$ outside the line through $s_{t-2},q_{t-1}$, then order the other two entries freely. The pair is independent by adjacency. We have filled every column except $m-1,0,1$.

There is one possible difficulty. Row $m-2$ need not be adjacent to row $0$, so $s_{m-2}$ could be parallel to $p_0$, and then the middle pair in the table below would be dependent. We therefore choose now the order of the two uncommitted entries $q_{m-2},s_{m-2}$ of row $m-2$. They lie in columns $m-1$ and $0$, which are not complete, so no finished column is affected.

The last row must avoid the following lines in the three slots.
\[
\begin{array}{c|c|c}
 \text{slot}&\text{column}&\text{forbidden line}\\\hline
 p_{m-1}&m-1&\cl(s_{m-3},q_{m-2})\\
 q_{m-1}&0&\cl(s_{m-2},p_0)\\
 s_{m-1}&1&\cl(q_0,p_1)
\end{array}
\]
The first and third pairs are independent by adjacency. The third line contains $q_0$, an entry of row 0, which is a neighbor of the last row; so it contains at most one entry of the last row. If it contains such an entry $u$, choose $s_{m-2}$ outside $\cl(p_0,u)$ from the two uncommitted entries of row $m-2$. Such a choice exists since $u$ is an entry of a neighbor of that row, so the line $\cl(p_0,u)$ contains at most one entry of row $m-2$. This guarantees independence of the middle pair and makes its line miss $u$. If there is no such $u$, choose either entry not parallel to $p_0$; at least one qualifies, since two entries of a row are never parallel. Use the other entry as $q_{m-2}$.

These two slots have not appeared in a completed column, even when $m=3$. Then row $m-2$ is row 1, its entry $p_1$ stays fixed, and its other two entries lie in columns 2 and 0.

Each of the three lines now contains an entry of a neighbor of the last row, namely $q_{m-2}$, $s_{m-2}$ and $q_0$, hence each forbids at most one entry of the last row. Each slot allows at least two entries. No entry is forbidden in both the middle and the third slot: the only entry the third line can forbid is $u$, and $u$ is not forbidden by the middle line. So no entry is forbidden in all three slots. Each slot admits at least two entries and any two slots admit at least two together. These are Hall's conditions for three slots, so Hall's theorem~\cite{H} gives the required permutation. This proves the cyclic lemma.\done

The construction needs only a bounded number of rank tests per row. To see why the parallelism check matters, take a rank-three uniform matroid on points $0,\ldots,10$ and give point $0$ a parallel copy. In the provisional order
\[
 (0,1,2),\quad(3,4,5),\quad(6,7,0),\quad(8,9,10)
\]
the two copies of $0$ meet in column zero. Adjacent rows are in general position, and row $2$ is not adjacent to row $0$. The third line in the table, through $1$ and $3$, contains no entry of the last row, yet interchanging $7$ and the second $0$ is necessary if only the two uncommitted slots and the last row may change.

\section{Lifting through a flag}\label{lift}
\noindent\textit{Proof of Theorem~\ref{all}.}
Fix a partition of the residues modulo $n$ into cyclic intervals $I_j$ of lengths $d_j$. In layer $j$ each row contributes a basis of $(M|F_j)/F_{j-1}$ by the contraction rank formula. We now order the entries of each row inside each layer. Row $i$ then places its layer $j$ entries in the columns obtained by adding its interval of offsets to $i$ modulo $n$. Together these intervals use every cell of the row exactly once.

It remains to order each layer. A layer of rank one is immediate. For a layer of rank three with interval $\{\alpha,\alpha+1,\alpha+2\}$, the entries of the rows in it are $n$ bases of a rank-three matroid. Apply the cyclic lemma and put $p_i,q_i,s_i$ at offsets $\alpha,\alpha+1,\alpha+2$. This is the cyclic lemma after a column shift, and column $c$ then receives $\{p_c,q_{c-1},s_{c-2}\}$, a basis of the layer.

For a layer of rank two, each row has two entries with distinct directions in the rank-two layer. Order them as left and right entries $u_i,v_i$ so each right entry differs from the next left entry, including across the closing edge. Then column $c$ receives $\{u_c,v_{c-1}\}$, a basis of the layer. To find such orders, fix the order of the first row. Suppose the orders of rows $0,\ldots,k-1$ are fixed. Row $k$ must put in its left slot an entry whose direction differs from that of $v_{k-1}$. As long as the preceding right direction occurs in the next pair, the left entry of row $k$ is forced to be the other one, so the outgoing right direction is again that same direction. At the first row where it does not occur, both choices become possible. Once two are possible, both choices remain possible at every later step, since one of the preceding choices avoids any proposed left entry. At the end either choose a direction avoiding the first left entry, or use the forced first right direction, which differs from it because row 0 is a basis.

Each column now contains a basis of every layer. In increasing flat order the union through layer $j$ is a basis of $F_j$, by contraction: the entries of the column in layer $j$ are independent modulo $F_{j-1}$, so they raise the rank from $r(F_{j-1})$ to $r(F_j)$. For $j=b$ the column is a basis of $M$. This proves the theorem.\done

\section{A six-row example}\label{example}
On the points $0,\ldots,8$ take a simple rank-three matroid whose only dependent triples of distinct points are
\[
           012,\ 345,\ 046,\ 136,\ 057,\ 237,\ 158,\ 248.
\]
Here $012$ denotes $\{0,1,2\}$. No two listed triples share a pair, so a line contains at most one point besides the two that span it. Hence any independent pair extends using an element of any basis: three points of a basis cannot lie on a line. This is the non-Pappus matroid.

Take the direct sum of two copies $a,b$. A basis contains a basis of each copy. Each point that occurs twice in the table below is given two distinct parallel elements, one for each place where it occurs. Here $a_5$ denotes the occurrence of point $5$ in copy $a$. Offsets $0,1,2$ are reserved for $a$ and $3,4,5$ for $b$, so Theorem~\ref{all} is applied to the flag through the copy $a$, whose increments are three and three. Use the following input triples and the indicated output.
\[
\begin{array}{c|cc|cccccc}
 &\multicolumn{2}{c|}{\text{input}}&\multicolumn{6}{c}{\text{output columns}}\\
 i&a&b&0&1&2&3&4&5\\\hline
 0&512&417&a_5&a_1&a_2&b_4&b_1&b_7\\
 1&182&286&b_6&a_8&a_1&a_2&b_8&b_2\\
 2&360&318&b_3&b_1&a_3&a_6&a_0&b_8\\
 3&634&370&b_7&b_3&b_0&a_3&a_6&a_4\\
 4&870&254&a_0&b_2&b_4&b_5&a_7&a_8\\
 5&475&560&a_4&a_7&b_5&b_6&b_0&a_5
\end{array}
\]
Placing the inputs in their listed order at the prescribed cyclic offsets fails in all six columns: in each column the three entries of at least one copy are dependent. The output succeeds in all six. For instance column 0 now has triples $504$ and $637$, both independent.

\hd{Why layers of increment three matter}
Theorem~\ref{prefix} does not apply to any five of these rows, whatever flag is used. Each point appears twice in the table, so a flat contains two elements for each of its points. Five rows adapted to a flag must each meet its first positive flat $F_1$ in $r(F_1)$ entries, and $r(F_1)\le3$ by the hypothesis on the increments. So $F_1$ would have to contain at least five times $r(F_1)$ elements.

A rank-one flat has two elements and a rank-two flat has at most six. Neither can meet five rows in bases. A rank-three flat that is not a full copy is the union of a rank-one flat of one copy and a rank-two flat of the other. It has at most four points and thus at most eight elements, short of the fifteen required. The only possible first flats of rank at most three for five rows are the full copies. Thus no flag for five of these rows can start with an increment of one or two.

Each copy has nine points, more than the seven possible in binary rank three. In either copy, removing any one row still leaves all nine points among the entries of the other five. So the restriction of the copy to those entries is not representable over $\mathbb F_2$, which excludes a binary first increment of three. Theorem~\ref{all}, which needs no representation, uses the chain through one full copy.

\section{Arranging the prefix}\label{arrange}
\noindent\textit{Proof of Theorem~\ref{prefix}.}
The proof has three steps. We first give a condition on the placed columns under which any last basis completes the array. We then place the $n-1$ rows by cyclic offsets, which reduces that condition to requirements inside single layers. Finally we show how to meet these requirements.

Fix a rank-preserving extension $N$ of $M$ and compute closures there. Write $\rho$ for the rank function of $N$. Every set of old elements has the same rank in $N$ as in $M$, because $N|E(M)=M$. Replace every $F_j$ by its closure in this extension. This changes no rank on old entries, including ranks in contractions by the lower flats: the rank of a set $X$ of old entries in such a contraction is $\rho(X\cup F_{j-1})-\rho(F_{j-1})$, and closure changes no rank. The construction uses only those old ranks. Hence the same arrangement of the rows serves every extension and every last basis.

\hd{The matching criterion}
Suppose the $n-1$ rows are placed and the $n-1$ entries in each column are independent. Let $H_c$ be the span of the entries of column $c$ in $N$, a flat of rank $n-1$. An element of the last basis $B^*$ completes column $c$ to a basis exactly when it lies outside $H_c$. So the $n$ elements of $B^*$ must be assigned to distinct columns, each outside the span of its column. Say that an element fits the columns it completes. By Hall's theorem~\cite{H} such an assignment exists if every nonempty set $J$ of columns has at least $|J|$ elements of $B^*$ that fit at least one column of $J$. It suffices that for every nonempty set $J$ of columns
\[
             \rho\bigg(\bigcap_{c\in J}H_c\bigg)\le n-|J|.          \tag{1}
\]
Indeed, an element that fits no column of $J$ lies in every $H_c$ with $c\in J$, hence in their intersection. At most $n-|J|$ elements of the last basis lie in this intersection, because $B^*$ is independent. For bases of $M$ itself the same condition is necessary as well; see Proposition~19 of~\cite{E}.

For completeness, here is the part of Hall's theorem that is used. Suppose a maximum matching between columns and elements misses a column. Grow the alternating search tree from all missed columns. Every element reached is matched back to a column reached before it, and every neighbor of a reached column is reached. So the set $Z$ of reached columns has all its neighbors matched to columns of $Z$ other than the roots. Then $Z$ has more columns than neighbors, contrary to the count.

\hd{Cyclic positions}
Use rows $1,\ldots,n-1$ and columns $0,\ldots,n-1$ modulo $n$. Row 0 is absent. Partition the $n$ offsets, that is the residues modulo $n$, into disjoint consecutive intervals of lengths $d_j$, one interval $I_j$ for each layer. The order of the intervals can be chosen freely. The entries of a row in layer $j$ are assigned to the offsets of $I_j$, one each, and row $k$ puts its entry of offset $a$ in column $k-a$. Replacing each offset $a$ by $-a$ turns this into the rule of Theorem~\ref{all}, with the intervals reflected about $0$. Column $c$ receives from row $k$ the entry of offset $k-c$. As $k$ runs from $1$ to $n-1$ this is every offset except $-c$, which would come from row 0. So column $c$ misses just the offset $-c$. Every layer is complete in that column except the layer whose interval contains this offset. Call the column full in the first kind of layer and short in the second. Each column is short in exactly one layer.

Within a layer of increment $d$ we impose the following local conditions. The $d$ entries of every full column must form a basis of the layer. The $d-1$ entries of every short column must be independent in the layer. For $d=2$ the spans of the two short columns must be distinct. For $d=3$ the three short pairs must span three distinct planes with zero common intersection in the representing binary space. We establish these local conditions below. For the binary test we use a representation only of the given layer entries.

\hd{Why the local conditions imply (1)}
First, the placed entries of each column are independent. Combining independent sets of successive layers preserves independence. Here we use diminishing returns, the fact that a fixed set gains no more rank when added to a larger set: an element independent even after contracting all of the lower flat is independent over the lower entries actually used. So each column has $n-1$ independent entries, as the matching criterion assumes.

Second, consider a column $c$ short in layer $j$. Its entries in the lower layers form a basis of $F_{j-1}$ and span $F_{j-1}$. Its span meets $F_j$ precisely in the flat $K_c$ obtained by adding the entries of the column in layer $j$ to $F_{j-1}$ and taking closure. Indeed the higher entries are independent modulo $F_j$, so adding them cannot bring any further element of $F_j$ into the span: if $W$ denotes the higher entries, then $\rho(S\cup W)=\rho(S)+|W|$ for every $S\subseteq F_j$, by diminishing returns. By the local conditions, $K_c$ is a hyperplane of $F_j$.

Third, let $J$ be a nonempty set of columns, and intersect the spans $H_c$ with $c\in J$ in descending order of the layer in which $c$ is short, starting from the whole matroid. Before the cuts of layer $j$, the current flat contains $F_j$, because every earlier cut comes from a higher layer and its span contains the closure of $F_j$. Each new intersection costs at least one rank if an actual element of $F_j$ satisfies the previous cuts but fails the new one. So for each cut we need an element of $F_j$ with that property. The first cut is proper: any element of $F_j$ outside $K_c$ will do, and one exists because $K_c$ is a hyperplane. For a second cut in the layer, distinct hyperplanes of $F_j$ are incomparable, so some element of the first lies outside the second.

For three cuts in one layer we need an entry that satisfies two cuts and fails the third. Here we use the binary representation. Each short pair spans a plane of $\mathbb F_2^3$, and a binary plane contains three nonzero directions. Fix one of the three planes. Its intersections with the other two planes give distinct directions in it, since the three planes have zero common intersection. Its two independent entries realize two of its three directions, so they realize at least one of these two. Take the two planes sharing that realized direction first. The corresponding entry survives both cuts and fails the third. The witness is an actual earlier entry, so its incidences persist in the extension. This proves (1) without assuming modularity of the ambient matroid.

\hd{The layers of increment one and two}
An increment of one requires no choice. A full column receives a nonloop in the layer, and the unique short column has no entry of that layer.

For an increment of two with interval $a,a+1$, write $(u_k,v_k)$ for the entries of row $k$ in those two offsets, in order. Regard nonloops in a rank-two layer as directions, two being equal exactly when they are parallel. Each row has two entries of distinct directions, since they form a basis of the layer. In a full column the pair is $u_k,v_{k+1}$ for some $1\le k<n-1$, because both lie in column $k-a$. The two short columns contain $v_1$ and $u_{n-1}$. We require
\[
           u_k\ne v_{k+1}\quad(1\le k<n-1),\qquad v_1\ne u_{n-1},
\]
where the inequalities compare directions. In fact the order of \emph{any one row} in this layer may be prescribed.

\pf Fix that order in row $i$. We choose the orders of rows $i+1,\ldots,n-1$ moving forward from $u_i$. The second entry $v_{k+1}$ of row $k+1$ must differ from $u_k$. If only one outgoing direction $u_{k+1}$ is possible from a fixed $u_k$, it must equal $u_k$, since the other slot must avoid $u_k$. If both are possible, then both outgoing directions remain possible at every subsequent step: for either chosen outgoing direction at the next row, its other entry can be avoided by one of the two preceding possibilities. Thus the set of possible $u_{n-1}$ is either the singleton $u_i$ or has two elements.

Apply the same argument backward starting from $v_i$, with the two slots exchanged. The possible $v_1$ form either the singleton $v_i$ or a set of size two. The two sides can be chosen independently since the middle row has already been fixed. The two singleton values differ, so in every case distinct endpoints can be chosen. This also covers a path with just one row, whose endpoints are the two entries of that row.\done

\section{A four-case certificate for binary triples}\label{certificate}
By hypothesis, the layer restricted to the entries of the rows is representable over $\mathbb F_2$. It has rank three. So in a layer of increment three we regard the ordered entries $(a_k,b_k,c_k)$ of row $k$ as nonzero vectors of a binary space $\mathbb F_2^3$. Translating the column indices, we may take their offsets to be $0,1,2$. Then row $k$ places them in the columns $k$, $k-1$ and $k-2$. Put $q=n-1\ge2$. Column $i$ holds $a_i$, $b_{i+1}$ and $c_{i+2}$. It is full unless one of the rows $i,i+1,i+2$ is row 0. For $q=4$ the layer looks as follows.
\[
\begin{array}{c|ccccc}
 &0&1&2&3&4\\\hline
\text{row }1&b_1&a_1&&&c_1\\
\text{row }2&c_2&b_2&a_2&&\\
\text{row }3&&c_3&b_3&a_3&\\
\text{row }4&&&c_4&b_4&a_4
\end{array}
\]
The full triples are $a_i,b_{i+1},c_{i+2}$ for $1\le i\le q-2$. The three short pairs are
\[
            (b_1,c_2),\qquad(c_1,a_q),\qquad(a_{q-1},b_q).
\]
Here angle brackets denote linear span. After $k\ge2$ rows retain the state
\[
 L=\langle b_1,c_2\rangle,\quad C=c_1,\quad a=a_k,\quad
 R=\langle a_{k-1},b_k\rangle .
\]
Thus $L$ is the plane of the first short pair, $R$ is the plane of the first two entries of the next full triple, and $C$ will form the second short pair with the final value $a_q$ of $a$. Require $C\notin L$ and $L,\langle C,a\rangle,R$ to be distinct planes with zero common intersection. A next basis can be ordered $(x,y,z)$ if $z\notin R$ and the new state $(L,C,x,\langle a,y\rangle)$ passes the same tests. This completes the next full triple and leaves all earlier triples unchanged. When the last row is placed, the three planes are the spans of the three short pairs, so the requirements are the local conditions of the layer.

\hd{Reducing the states}
Encode the seven nonzero vectors by $1,\ldots,7$, with unit vectors $1,2,4$ and addition given by bitwise exclusive or. Planes are listed by their three nonzero members. For initialization normalize the first ordered basis to $(1,2,4)$ by a linear change of coordinates.

For continuation let $t$ be the unique nonzero vector of $L\cap\langle C,a\rangle$, and $u$ the unique nonzero vector of $L\cap R$. Since the three planes have zero common intersection, $t\notin R$, so $t\ne u$. Hence $(t,u,C)$ is a basis. Send it to $(1,2,4)$. Now $L=123$, $C=4$, and $a=1$ or $5$, because $t=1$ lies in $\langle C,a\rangle$ and $a\ne C$. The plane $R$ contains $2$ and misses $1$. It is either $246$ or $257$. These choices give just four tests up to change of coordinates.

\hd{Checking the certificate}
The 28 unordered incoming bases appear in lexicographic order below, in seven groups of four. Each digit of the table chooses the indicated permutation of the corresponding increasing triple. The six permutations, in order, are $123,132,213,231,312,321$ as permutations of positions. Read groups of four digits under the corresponding group of four bases. The line Initial refers to the order of row 2 after row 1 has been normalized. Each other line is labeled by $(a,R)$ before the step, with $L=123$ and $C=4$.
\begin{center}\small
\begin{tabular}{@{}rllll@{\qquad}rllll@{}}
\toprule
Group&\multicolumn{4}{c}{Bases}&Group&\multicolumn{4}{c}{Bases}\\\midrule
1&124&125&126&127&5&245&247&256&267\\
2&134&135&136&137&6&345&346&357&367\\
3&146&147&156&157&7&456&457&467&567\\
4&234&235&236&237&&&&&\\\bottomrule
\end{tabular}
\par\penalty10000\vspace{\medskipamount}\penalty10000\noindent
\begin{tabular}{@{}l*{7}{c}@{}}
\toprule
Input &1&2&3&4&5&6&7\\\midrule
Initial & \texttt{4141} & \texttt{4141} & \texttt{6622} & \texttt{2222} & \texttt{1121} & \texttt{1614} & \texttt{5531}\\
$(1,246)$ & \texttt{4444} & \texttt{4444} & \texttt{6666} & \texttt{2222} & \texttt{1121} & \texttt{1611} & \texttt{5533}\\
$(1,257)$ & \texttt{4444} & \texttt{4444} & \texttt{6666} & \texttt{2222} & \texttt{2212} & \texttt{2162} & \texttt{6645}\\
$(5,246)$ & \texttt{4141} & \texttt{4121} & \texttt{6622} & \texttt{2121} & \texttt{1121} & \texttt{1623} & \texttt{5531}\\
$(5,257)$ & \texttt{1616} & \texttt{1612} & \texttt{2244} & \texttt{1515} & \texttt{5535} & \texttt{5142} & \texttt{4452}\\
\bottomrule
\end{tabular}
\end{center}
For each digit, let $(x,y,z)$ be the order of the incoming basis that it selects. For the initial line form $L=\langle2,z\rangle$, $R=\langle1,y\rangle$, $C=4$, $a=x$. The other lines give $(a,R)$ before the step. Check $z\notin R$ on those lines and form the updated state above. In each resulting state, each displayed pair must consist of distinct vectors, $C$ must miss $L$, and the three lists of nonzero plane members must have empty common intersection. These checks use just the rule that $v,w$ generate the nonzero list $v,w,v+w$. They also imply the planes are distinct.

For example, in state $(1,246)$ the basis $124$ has digit $4$, giving $(x,y,z)=(2,4,1)$. Here $1$ misses $246$ and the resulting planes are $123,246,145$, with no common nonzero member. Applying the table after a change of coordinates and undoing that change orders every incoming row. With two rows only the initialization is needed. This proves the local conditions, hence Theorem~\ref{prefix}.\done

\hd{A limit of this continuation rule}
The binary continuation test does not hold over every field. In $\mathbb F_3^3$ write three digits for the three coordinates. Use the ordered prefix
\[
             (112,100,001),\qquad(101,010,110),
\]
and offer the next basis $\{001,112,122\}$. The retained state has $L$ the plane of the first two coordinates, $C=001$, $a=101$, and $R=\langle112,010\rangle$. These are valid data. For example $L\cap R$ is the line of $010$, outside $\langle C,a\rangle$ except at zero. The plane $\langle C,a\rangle$ is the plane of the first and third coordinates, and the three planes meet in pairs along the lines of $100$, $010$ and $102$.

The only permissible $z$ outside $R$ is $001$. For $(x,y)=(112,122)$ the three final planes all contain $110$. For $(x,y)=(122,112)$ they all contain $120$. Thus neither order works, and the rule cannot continue. Yet the same three row bases admit the good orders
\[
             (112,100,001),\qquad(101,110,010),\qquad(112,001,122).
\]
Here the full triple is independent, and the short planes have trivial common intersection. These facts follow by taking spans modulo three. The example concerns a fixed partial order, namely the order of the first two rows. It leaves open the possibility of a different prefix construction over larger fields.

\end{document}